\documentclass[11pt]{article}
\pdftrailerid{}

\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,tikz,xcolor}
\usepackage{float}
\usepackage[colorlinks=true,linkcolor=teal!55!black,citecolor=teal!55!black,urlcolor=teal!55!black]{hyperref}
\hypersetup{pdftitle={Chamber equilibration on a three-fermion Coulomb nodal domain},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{prop}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathcal E}\newcommand{\capg}{\operatorname{Cap}_g}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\re}{\operatorname{Re}}\newcommand{\TV}{d_{\rm TV}}
\DeclareMathOperator{\spanop}{span}\newcommand{\one}{\mathbf1}
\newcommand{\ds}{\,d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\clip}{\operatorname{clip}_{[0,1]}}
\numberwithin{equation}{section}
\title{\bfseries Chamber equilibration on a three-fermion Coulomb nodal domain}
\author{Mark Gladden - Astra models\\[2pt]\small\href{https://eqp.ai}{EQP.ai research laboratory}}
\date{}
\begin{document}\maketitle
\begin{abstract}
At zero coupling, the antisymmetric ground state of three spin-polarized planar fermions in a harmonic trap of frequency ratio three has three positive ordering chambers. For weak repulsive Coulomb coupling \(g\), we study the Dirichlet operator on the exact positive set, without imposing antisymmetry on its test functions. After zero extension, its ground, soft and total low projections are within \(O(g)\) of the free chamber projections. For fixed positive-volume reservoirs compactly inside distinct chambers, the capacity computed with the unconditioned weight divided by the doubly degenerate soft gap is \(1/12+O(g)\). The gap divided by \(g^3\) differs from \(I/(18\pi)\), for an explicit positive response integral \(I\), by \(O(g^{3/32}\log^3(1/g))\). At times \(t/g^3\), starting from mixtures of cell-conditioned equilibrium laws, any fixed number of cell observations is within \(O(g^{1/12})\) in total variation of a triangle chain with rate \(I/(54\pi)\) to each other vertex. The bound allows coincident observation times although full operator-norm convergence fails at zero. It is not a trajectory, first-passage or real-time quantum law.
\end{abstract}

\section{What does a chamber observation measure?}
Prepare the ground-state diffusion in equilibrium conditional on a single angular cell. If the clock is read at scaled time \(t\), the probability of observing that same cell tends to
\[
  \tfrac13+\tfrac23 e^{-\kappa t},\qquad \kappa=I/(18\pi).
\]
The probability of observing either specified different cell tends to
\((1-e^{-\kappa t})/3\). These are endpoint probabilities. The three-particle configuration may have left the cell and returned
between observations. Even a very accurate
endpoint estimate does not measure the chance of never having left.

Here the clock runs at \(g^{-3}\) times ordinary diffusion time. We obtain
both the clock and its coefficient from the actual nodal Dirichlet problem,
not from fitting a transition matrix. Three ingredients play different
roles. Angular cutoffs construct a near-orthonormal low basis with small
form energy. A fixed fourth-eigenvalue separation turns these trial
functions into projection estimates. Finally an interior recovery, not just a
capacity upper bound, identifies the spectral clock. Chamber indicators
preserve the \emph{limiting} low space exactly. This last fact permits arbitrarily
short gaps between a fixed number of observations. Figure~\ref{fig:wedges} shows the
free geometry and the limiting endpoint probabilities.

\paragraph{Relation to earlier work.}
Ceperley \cite{cep} developed the tiling picture for fermion nodes, and
Mitas's three-particle closed shell \cite[Eq.~(2)]{mit} has polynomial
orbitals \(1,x,y\) and two nodal cells. Our \(3{:}1\) trap fills
\(1,x,x^2\) instead: its longitudinal Vandermonde has three positive
ordering chambers. Gladden
\cite{gla} classifies weak-coupling nodal topology for two populations,
each containing at least two particles, and distinguishes nodal counts from rates. We do not use that
classification as a transport theorem, or as a connectivity theorem for
our one-component model. Shumway and Ceperley \cite[Eqs.~(8)--(10)]{sc}
describe how a small interaction opens a crossing in a two-species density
matrix: the offset of the quadratic node varies along the intersection.
Beck, Gupta and Marzuola \cite[Thm.~1.3]{bgm} prove a square-root opening
for a Dirichlet eigenfunction when one side of a rectangle is perturbed.
Here the first Coulomb response acts on a cubic node; we need the
conductance through the resulting openings, not just their width.

Two related results concern prescribed changes of domain. Costabel et al.\
\cite[Thm.~6.1]{cddm} give a convergent two-scale expansion for a Dirichlet
Poisson problem under a self-similar perturbation of a cone tip.
Abatangelo, L\'ena and Musolino \cite[corrected Thm.~1]{alm} determine
the leading shifts of a multiple Dirichlet eigenvalue when a small hole
is removed from a planar domain. In our problem the positive chambers
join rather than lose a set. Both the shape of the openings and the
vanishing weight in their energy come from the same eigenfunction.

Capacity controls small eigenvalues in smooth multiwell diffusions
\cite{bgk}; the Morse--Bott formula of Assal, Bony and Michel
\cite[Thm.~1.7]{abm} integrates over separating saddle manifolds.
Bony and Michel \cite[Prop.~2.1]{bm} obtain an exact soft doublet for
their reversible three-well model. Michel and Zworski
\cite[Thm.~4, Fig.~3]{mz} approximate the evolution of prepared well
states uniformly down to time zero; their cyclic example gives a triangle
for three wells. Those smooth-potential models have exponentially small
rates. Here the leading rate comes from matching the transverse opening
energies to fixed interior reservoirs in the moving nodal domain.

Ground-state diffusions, Dirichlet forms and graph limits have an
established theory \cite{car,fot,post}. For processes with sets collapsed
to points, Chen and Peng \cite[proof of Thm.~4.3]{cp} alternate
multiplication by observables with semigroup evolution to compare
finite observations at strictly increasing times. The distinction from
trajectory convergence also occurs in metastability \cite{llm}.
Our readout distinguishes the particle orderings; its slow clock does
not establish slow equilibration for permutation-invariant observables.

\section{Model, normalizations and results}
Use oscillator units with \(\hbar=m=\omega_x=1,\ \omega_y=3\).
In each Cartesian direction use orthonormal Jacobi variables:
\(x_1=X/\sqrt3+u/\sqrt2+v/\sqrt6\),
\(x_2=X/\sqrt3-u/\sqrt2+v/\sqrt6\),
\(x_3=X/\sqrt3-2v/\sqrt6\); likewise \(Y,p,q\) for the three
\(y_i\). Write \(z=(u,v)\), \(w=(p,q)\), \(\zeta=u+iv\),
\(r=|z|\) and \(S_0=r^2+3|w|^2\). The center of mass separates.
On relative space the operator and free normalized state are
\begin{align}
 H_g&=-\tfrac12\Delta+U+gV,\quad
 U=\tfrac12(r^2+9|w|^2),\quad
 V=\sum_{i<j}\big[(x_i-x_j)^2+(y_i-y_j)^2\big]^{-1/2},\\
 \psi_0&=\pi^{-1} e^{-S_0/2}\re(\zeta^3),\qquad E_0=7 .
\end{align}
Let \(\psi_g\) be the normalized real antisymmetric ground state with
positive free overlap. Write \(D_g=\{\psi_g>0\}\),
\(A_g=H_{g,D_g}-E_g\) for the Dirichlet realization on
\emph{all} functions on \(D_g\), and \(J_g\) for zero extension to
\(\mathcal H=L^2(\R^4)\). In particular, \(J_gJ_g^*=M_{D_g}\) is
multiplication by the support indicator. No artificial exterior spectrum is
added. The normalized positive-domain ground vector is
\(\phi_g=\sqrt2\,(\psi_g)_+\). An odd exchange swaps signs, so
\(\int_{D_g}\psi_g^2=1/2\). We use the latter, unconditioned normalization
for
\[
 \E_g(f)=\tfrac12\int_{D_g}\psi_g^2|\nabla f|^2,\qquad
 \capg(B_-,B_+)=\inf_{f|_{B_-}=0,\ f|_{B_+}=1}\E_g(f).
\]
Reservoirs are measurable sets of positive measure with compact closures
in distinct free positive chambers, held fixed as \(g\downarrow0\).
The constraints hold a.e.; competitors are locally \(H^1\) with finite
energy. No condition is imposed on a third electrode or on the side wall.

The free chambers \(C_i\), \(i=0,1,2\), are the open angular wedges
\(|\arg\zeta-2\pi i/3|<\pi/6\) modulo \(2\pi\), with unrestricted \(w\).
For observations, extend them to half-open cells \(G_i\) by replacing the
angular interval with \([-\pi/3,\pi/3)\) around its center. Assign the
axis arbitrarily. Put
\[
 e_i=\sqrt6\,\psi_0\one_{C_i},\quad S=\spanop\{e_0,e_1,e_2\},
 \quad P=\operatorname{proj}_S.
\]
The unit ground vector and the two free projections are
\[
 \phi_0=3^{-1/2}\sum_i e_i,\qquad P^0=\phi_0\phi_0^*,\qquad P^s=P-P^0 .
\]
Integration gives free mass \(1/6\) per positive wedge; the \(e_i\) are
orthonormal. In the following \(P_g,P_g^0,P_g^s\) denote the zero
extensions of the three-dimensional low projection, the ground projection
and their difference. Let \(\rho(g)=g^{3/32}[\log(1/g)]^3\).

\begin{theorem}[Physical clock and low space]\label{th:s}
For all sufficiently small \(g>0\), the ordered relative eigenvalues of
\(A_g\), starting at index zero, satisfy
\[
 0=\lambda_0<\lambda_1=\lambda_2=\gamma_g,\qquad
 \lambda_3\longrightarrow2 .
\]
With the positive explicit coefficient \(I\) of \eqref{eq:I},
\begin{align}
 \norm{P_g-P}+\norm{P_g^0-P^0}+\norm{P_g^s-P^s}&\le Cg,\label{eq:proj}\\
 \left|\frac{\capg(B_-,B_+)}{\gamma_g}-\frac1{12}\right|&\le C_Bg,\qquad
 \left|\frac{\gamma_g}{g^3}-\kappa\right|\le C\rho(g).\label{eq:gap}
\end{align}
If \(T_g(t)=J_g e^{-tA_g/g^3}J_g^*\) and
\(K(t)=P^0+e^{-\kappa t}P^s\), then
\begin{align}
 \norm{T_g(t)-K(t)}&\le C[g+\rho(g)]+e^{-t/g^3}\quad(t>0),\label{eq:full}\\
 \sup_{t\ge0}\norm{(T_g(t)-K(t))P}&\le C[g+\rho(g)].\label{eq:preg}
\end{align}
On intrinsic time \(t/\gamma_g\), replace \(\kappa\) by one,
\(C[g+\rho(g)]\) by \(Cg\) and the last exponential in \eqref{eq:full}
by \(e^{-t/\gamma_g}\).
\end{theorem}
Thus the full norm error is \(O(g^{1/12})\) once
\(t\ge g^3\log(1/g)\), in the scaled \(t\) coordinate. This is an upper
bound on a sufficient initial layer, not an assertion of its optimality.
No usable numerical threshold or optimal exponent is asserted.

\begin{theorem}[Fixed finite observations]\label{th:m}
Let \(X_g\) be the reversible diffusion of the positive ground state and
\(\nu_g=\phi_g^2\ds x\) its stationary probability. For any probability
vector \(q=(q_i)\), start with density \(3\sum_iq_i\one_{G_i}\)
relative to \(\nu_g\). Let \(Y_g(t)\) be the cell containing
\(X_g(t/g^3)\), and let \(Y(t)\) be the continuous-time chain, initially
\(q\), with off-diagonal rates \(\kappa/3=I/(54\pi)\). For fixed integer
\(n\ge0\),
\[
 \sup_{q,\;0=t_0\le\cdots\le t_n}
 \TV\big(\mathcal L(Y_g(t_0),\ldots,Y_g(t_n)),
          \mathcal L(Y(t_0),\ldots,Y(t_n))\big)
 \le C_n[g+\rho(g)]\le C_n' g^{1/12}.
\]
The bound on the intrinsic clock is \(C_ng\), with rates \(1/3\).
Furthermore for \(D_0=\bigcup_i C_i\) and every \(T\ge0\),
\[
  \mathbb E_{g,q}\int_0^T\one_{D_g\setminus D_0}(X_g(t/g^3))\,dt
  \le CTg^2
\]
uniformly over these starts.
\end{theorem}
No microscopic point-start assertion is made. The prelimit labels need not
be Markov, and \(n\) is not allowed to grow in the bound. Tensoring the relative low modes with the center-of-mass ground factor
preserves the soft gap and the cell laws. The fourth shifted eigenvalue
in full space is one, not the relative limit two.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,base/.style={draw=black!63,line width=.45pt},
    title/.style={font=\small\bfseries},ink/.style={draw=teal!70!black,line width=1pt}]
  \begin{scope}[shift={(1.45,0)}]
    \node[title] at (0,1.62) {(a) Free geometry};
    \foreach \ang/\cell in {0/0,120/1,240/2}{
      \fill[teal!22] (0,0)--(\ang-30:1.16)
           arc[start angle=\ang-30,end angle=\ang+30,radius=1.16]--cycle;
      \draw[teal!64!black,thin] (\ang-30:1.16)--(0,0)--(\ang+30:1.16);
      \draw[black!60,densely dashed] (0,0)--(\ang+60:1.36);
      \node at (\ang:.79) {$C_{\cell}$};}
    \draw[black!35] (0,0) circle(1.16);
  \end{scope}
  \begin{scope}[shift={(5.05,0)}]
    \node[title] at (0,1.62) {(b) Limit chain};
    \coordinate (A) at (0:1.15);\coordinate (B) at (120:1.15);\coordinate (C) at (240:1.15);
    \draw[ink] (A)--(B)--(C)--cycle;
    \foreach \p/\i in {A/0,B/1,C/2}{
        \node[circle,draw=teal!70!black,fill=white,inner sep=2.2pt] at (\p){$\i$};}
    \node[font=\footnotesize] at (0,-1.40) {$\kappa/3$ each way};
  \end{scope}
  \begin{scope}[shift={(8.25,-.95)},x=1.20cm,y=2.03cm]
    \node[title] at (2,1.265) {(c) Endpoint probability};
    \draw[base] (0,1.05)--(0,0)--(4.10,0);
    \draw[thin,black!40,densely dotted] (0,{1/3})--(4,{1/3});
    \foreach \n in {0,1,2,3,4}{\draw[base] (\n,0)--++(0,-.034)
       node[below,inner sep=2pt,font=\footnotesize] {$\n$};}
    \foreach \y/\lab in {0/0,0.333333/{1/3},1/1}{
       \draw[base] (0,\y)--++(-.055,0)
       node[left,inner sep=2pt,font=\footnotesize] {$\lab$};}
    \draw[ink] plot coordinates {(0.000,1.000000000000) (0.025,0.983539941352) (0.050,0.967486283000) (0.075,0.951828990886) (0.100,0.936558278691) (0.125,0.921664601723) (0.150,0.907138650950) (0.175,0.892971347179) (0.200,0.879153835385) (0.225,0.865677479173) (0.250,0.852533855381) (0.275,0.839714748817) (0.300,0.827212147121) (0.325,0.815018235761) (0.350,0.803125393146) (0.375,0.791526185861) (0.400,0.780213364024) (0.425,0.769179856753) (0.450,0.758418767748) (0.475,0.747923370977) (0.500,0.737687106475) (0.525,0.727703576245) (0.550,0.717966540254) (0.575,0.708469912538) (0.600,0.699207757396) (0.625,0.690174285679) (0.650,0.681363851174) (0.675,0.672770947072) (0.700,0.664390202528) (0.725,0.656216379304) (0.750,0.648244368494) (0.775,0.640469187333) (0.800,0.632885976078) (0.825,0.625489994977) (0.850,0.618276621299) (0.875,0.611241346452) (0.900,0.604379773160) (0.925,0.597687612717) (0.950,0.591160682303) (0.975,0.584794902375) (1.000,0.578586294114) (1.025,0.572530976937) (1.050,0.566625166074) (1.075,0.560865170201) (1.100,0.555247389132) (1.125,0.549768311572) (1.150,0.544424512919) (1.175,0.539212653125) (1.200,0.534129474608) (1.225,0.529171800216) (1.250,0.524336531240) (1.275,0.519620645481) (1.300,0.515021195356) (1.325,0.510535306059) (1.350,0.506160173764) (1.375,0.501893063870) (1.400,0.497731309294) (1.425,0.493672308806) (1.450,0.489713525396) (1.475,0.485852484697) (1.500,0.482086773432) (1.525,0.478414037910) (1.550,0.474831982551) (1.575,0.471338368454) (1.600,0.467931011996) (1.625,0.464607783469) (1.650,0.461366605747) (1.675,0.458205452988) (1.700,0.455122349368) (1.725,0.452115367849) (1.750,0.449182628967) (1.775,0.446322299666) (1.800,0.443532592148) (1.825,0.440811762753) (1.850,0.438158110876) (1.875,0.435569977897) (1.900,0.433045746148) (1.925,0.430583837904) (1.950,0.428182714391) (1.975,0.425840874829) (2.000,0.423556855491) (2.025,0.421329228792) (2.050,0.419156602392) (2.075,0.417037618329) (2.100,0.414970952169) (2.125,0.412955312178) (2.150,0.410989438516) (2.175,0.409072102447) (2.200,0.407202105575) (2.225,0.405378279090) (2.250,0.403599483041) (2.275,0.401864605624) (2.300,0.400172562482) (2.325,0.398522296034) (2.350,0.396912774810) (2.375,0.395342992807) (2.400,0.393811968860) (2.425,0.392318746028) (2.450,0.390862391000) (2.475,0.389441993505) (2.500,0.388056665749) (2.525,0.386705541858) (2.550,0.385387777334) (2.575,0.384102548532) (2.600,0.382849052143) (2.625,0.381626504690) (2.650,0.380434142040) (2.675,0.379271218930) (2.700,0.378137008493) (2.725,0.377030801812) (2.750,0.375951907471) (2.775,0.374899651126) (2.800,0.373873375083) (2.825,0.372872437886) (2.850,0.371896213917) (2.875,0.370944093003) (2.900,0.370015480038) (2.925,0.369109794608) (2.950,0.368226470632) (2.975,0.367364956003) (3.000,0.366524712245) (3.025,0.365705214180) (3.050,0.364905949594) (3.075,0.364126418921) (3.100,0.363366134929) (3.125,0.362624622416) (3.150,0.361901417911) (3.175,0.361196069390) (3.200,0.360508135986) (3.225,0.359837187717) (3.250,0.359182805221) (3.275,0.358544579486) (3.300,0.357922111601) (3.325,0.357315012502) (3.350,0.356722902734) (3.375,0.356145412208) (3.400,0.355582179974) (3.425,0.355032853993) (3.450,0.354497090919) (3.475,0.353974555882) (3.500,0.353464922282) (3.525,0.352967871579) (3.550,0.352483093103) (3.575,0.352010283849) (3.600,0.351549148298) (3.625,0.351099398224) (3.650,0.350660752519) (3.675,0.350232937015) (3.700,0.349815684314) (3.725,0.349408733618) (3.750,0.349011830571) (3.775,0.348624727095) (3.800,0.348247181237) (3.825,0.347878957021) (3.850,0.347519824292) (3.875,0.347169558582) (3.900,0.346827940964) (3.925,0.346494757914) (3.950,0.346169801184) (3.975,0.345852867663) (4.000,0.345543759259)};
    \draw[orange!55!black,line width=1pt,dashed] plot coordinates {(0.000,0.000000000000) (0.025,0.008230029324) (0.050,0.016256858500) (0.075,0.024085504557) (0.100,0.031720860655) (0.125,0.039167699138) (0.150,0.046430674525) (0.175,0.053514326410) (0.200,0.060423082307) (0.225,0.067161260414) (0.250,0.073733072310) (0.275,0.080142625592) (0.300,0.086393926439) (0.325,0.092490882119) (0.350,0.098437303427) (0.375,0.104236907070) (0.400,0.109893317988) (0.425,0.115410071623) (0.450,0.120790616126) (0.475,0.126038314512) (0.500,0.131156446762) (0.525,0.136148211878) (0.550,0.141016729873) (0.575,0.145765043731) (0.600,0.150396121302) (0.625,0.154912857160) (0.650,0.159318074413) (0.675,0.163614526464) (0.700,0.167804898736) (0.725,0.171891810348) (0.750,0.175877815753) (0.775,0.179765406334) (0.800,0.183557011961) (0.825,0.187255002512) (0.850,0.190861689350) (0.875,0.194379326774) (0.900,0.197810113420) (0.925,0.201156193642) (0.950,0.204419658848) (0.975,0.207602548812) (1.000,0.210706852943) (1.025,0.213734511531) (1.050,0.216687416963) (1.075,0.219567414900) (1.100,0.222376305434) (1.125,0.225115844214) (1.150,0.227787743540) (1.175,0.230393673437) (1.200,0.232935262696) (1.225,0.235414099892) (1.250,0.237831734380) (1.275,0.240189677260) (1.300,0.242489402322) (1.325,0.244732346970) (1.350,0.246919913118) (1.375,0.249053468065) (1.400,0.251134345353) (1.425,0.253163845597) (1.450,0.255143237302) (1.475,0.257073757652) (1.500,0.258956613284) (1.525,0.260792981045) (1.550,0.262584008724) (1.575,0.264330815773) (1.600,0.266034494002) (1.625,0.267696108265) (1.650,0.269316697126) (1.675,0.270897273506) (1.700,0.272438825316) (1.725,0.273942316076) (1.750,0.275408685517) (1.775,0.276838850167) (1.800,0.278233703926) (1.825,0.279594118623) (1.850,0.280920944562) (1.875,0.282215011052) (1.900,0.283477126926) (1.925,0.284708081048) (1.950,0.285908642804) (1.975,0.287079562586) (2.000,0.288221572254) (2.025,0.289335385604) (2.050,0.290421698804) (2.075,0.291481190836) (2.100,0.292514523916) (2.125,0.293522343911) (2.150,0.294505280742) (2.175,0.295463948776) (2.200,0.296398947213) (2.225,0.297310860455) (2.250,0.298200258479) (2.275,0.299067697188) (2.300,0.299913718759) (2.325,0.300738851983) (2.350,0.301543612595) (2.375,0.302328503596) (2.400,0.303094015570) (2.425,0.303840626986) (2.450,0.304568804500) (2.475,0.305279003248) (2.500,0.305971667125) (2.525,0.306647229071) (2.550,0.307306111333) (2.575,0.307948725734) (2.600,0.308575473929) (2.625,0.309186747655) (2.650,0.309782928980) (2.675,0.310364390535) (2.700,0.310931495753) (2.725,0.311484599094) (2.750,0.312024046264) (2.775,0.312550174437) (2.800,0.313063312458) (2.825,0.313563781057) (2.850,0.314051893042) (2.875,0.314527953499) (2.900,0.314992259981) (2.925,0.315445102696) (2.950,0.315886764684) (2.975,0.316317521999) (3.000,0.316737643877) (3.025,0.317147392910) (3.050,0.317547025203) (3.075,0.317936790539) (3.100,0.318316932535) (3.125,0.318687688792) (3.150,0.319049291044) (3.175,0.319401965305) (3.200,0.319745932007) (3.225,0.320081406141) (3.250,0.320408597389) (3.275,0.320727710257) (3.300,0.321038944200) (3.325,0.321342493749) (3.350,0.321638548633) (3.375,0.321927293896) (3.400,0.322208910013) (3.425,0.322483573004) (3.450,0.322751454541) (3.475,0.323012722059) (3.500,0.323267538859) (3.525,0.323516064210) (3.550,0.323758453449) (3.575,0.323994858075) (3.600,0.324225425851) (3.625,0.324450300888) (3.650,0.324669623740) (3.675,0.324883531492) (3.700,0.325092157843) (3.725,0.325295633191) (3.750,0.325494084715) (3.775,0.325687636453) (3.800,0.325876409381) (3.825,0.326060521490) (3.850,0.326240087854) (3.875,0.326415220709) (3.900,0.326586029518) (3.925,0.326752621043) (3.950,0.326915099408) (3.975,0.327073566168) (4.000,0.327228120370)};
    \node[text=teal!70!black,anchor=west,font=\footnotesize] at (1.23,.72) {Same cell};
    \node[text=orange!55!black,anchor=west,font=\footnotesize] at (1.75,.13) {One other cell};
    \node[anchor=west,font=\small] at (4.20,0) {$\kappa t$};
  \end{scope}
\end{tikzpicture}%
\caption{From free chambers to endpoint observations. (a) Shaded wedges are the positive
chambers in the longitudinal plane; dashed rays delimit the larger observation cells.
The circle truncates the drawing, not the physical domain.
(b) Each edge carries the same rate in both directions.
(c) Starting in the equilibrium law conditioned on cell \(i\), the limiting probabilities are
\((1+2e^{-\kappa t})/3\) for \(i\) (solid) and \((1-e^{-\kappa t})/3\)
for a specified \(j\ne i\) (dashed). These curves are not finite-\(g\) data or
first-exit probabilities.}\label{fig:wedges}
\end{figure}
\section{The physical ground state and the soft subspace}\label{sec:space}
We first separate what uses the Coulomb equation from what uses only
finite-dimensional Hilbert-space geometry. In particular a capacity
coefficient, even if known exactly, does not control the embedding or
normalization of a low basis.

\paragraph{Analytic branch and tails.}
For an antisymmetric function, each pair-relative two-dimensional angular
Fourier series is odd under a half turn. With the orthonormal pair coordinate \(s_{ij}=(r_i-r_j)/\sqrt2\),
the angular Hardy inequality gives
\(\int |f|^2/|r_i-r_j|^2\le\tfrac12\int|\nabla_{s_{ij}}f|^2\).
Summing in orthonormal Jacobi coordinates gives
\(\|Vf\|^2\le(9/4)\|\nabla f\|^2\). Thus the simple free antisymmetric
ground state has an analytic Riesz vector
\(\chi_g=\Pi(g)\psi_0\), \(\psi_g=\chi_g/\|\chi_g\|\) for small real
\(g\). Indeed the three lowest one-particle orbitals have longitudinal quantum
numbers \(0,1,2\) and transverse number zero. Removing the Gaussian
factors and reducing the polynomial columns gives the Vandermonde
\(\det(1,x,x^2)\); the occupied orbitals determine the free ground
state uniquely up to phase. In its antisymmetric odd-\(z\),
even-\(w\) relative sector the energy increment is even, so the next
free energy is at least nine. On the circle of radius one about seven the
free resolvent gives \(\|V(H_0-\lambda)^{-1}\|\le9/\sqrt2\).
The full antisymmetric next energy is at least eight and \(V\ge0\);
the variational upper bound \(7+g\langle V\rangle_0\) identifies
the branch as the full antisymmetric ground at small positive \(g\).
The Riesz formula gives \(\|\chi_g-\psi_0\|\le Cg\) and
\(|E_g-7|\le Cg\); orthogonality gives \(\|\chi_g\|=1+O(g^2)\).
The branch is exactly odd under \(z\mapsto-z\).

We record also the particular weighted perturbation bounds used below.
For \(\theta=3/4\) and small positive \(g\),
\begin{equation}
 |\chi_g-\psi_0|\le Cg
 \begin{cases}
 r e^{-3\theta |w|^2/2},&r\le1,\\
 e^{-\theta S_0/2},&r\ge1 .
 \end{cases}\label{eq:tails}
\end{equation}
To see this, take a fixed small complex circle about \(g=0\).
Test the eigen-equation with the truncated weight
\(e^{2\min(aS_0/2,L)}\) for \(\theta<a<1\). The derivative loss is at
most \(a^2 U\). The Hardy bound and Young's inequality absorb the
potential term into a quarter gradient plus a constant, leaving
\(\int[(1-a^2)U-C]|e^{\min(aS_0/2,L)}\chi_g|^2\) bounded from above.
Splitting off a fixed sublevel set of \(U\) and removing \(L\) gives a
uniform weighted \(L^2\) bound. To obtain local gradient bounds across
collisions, use \(J=\sum_{i<j}|r_i-r_j|\); distributionally
\(\Delta J=2V\), \(|\nabla J|\le3\sqrt2\). The function \(v=e^{-gJ}\chi_g\)
satisfies
\[
 \Delta v+2g\nabla J\cdot\nabla v
   =[2(U-E_g)-g^2|\nabla J|^2]v .
\]
The product rule follows by localization and the preceding \(V\chi_g\in L^2\)
bound. On balls of radius comparable to \((1+|(z,w)|)^{-1}\), scaling
bounds both coefficients uniformly; subtract the center value of \(J\)
in the exponential multiplier. Caccioppoli and interior \(W^{2,p}\)
estimates successively with \(p=2,4,8\) bound the sup norm and the
Lipschitz constant by the local \(L^2\) norm times a polynomial in the
inverse radius. Decreasing the Gaussian exponent from \(a\) to
\(\theta\) absorbs that polynomial. These bounds for local averages and
bounded spatial difference quotients allow pointwise Cauchy estimates in
the coupling; the difference \(\chi_g-\chi_0\) costs \(O(g)\). For
\(r\le1\), subtract the common zero at \((0,w)\) and use the
Lipschitz bound along the segment. This proves \eqref{eq:tails}, for all
transverse positions, not just a compact set off the collision lines.

\paragraph{Admissibility of physical trials.}
Write \(\psi=\psi_g|_{D_g}\). The positive nodal restriction is an actual
Dirichlet-form ground vector: the compactly supported interior
\((\psi-\varepsilon)_+\) converge to it in energy and in the
potential norm by dominated convergence. Testing the eigen-equation on
a compact core, then closing, gives
\[
 a_g(\psi f,\psi f)=\tfrac12\int_{D_g}\psi^2|\nabla f|^2=\E_g(f)
\]
for the shifted Dirichlet form \(a_g\). For a Dirichlet-form vector \(u\), approximate by its compact smooth
core. Its quotients by \(\psi\) are Cauchy in the weighted norm and
weighted gradient norm by this identity. On compacts inside \(D_g\),
\(\psi\) is smooth and bounded below, so the limits are \(u/\psi\)
and its weak gradient. This proves the identity even for the unbounded
eigenfunction quotients used below. Conversely, for bounded
locally \(H^1\) functions with finite displayed energy, approximate by
\(f(\psi-\varepsilon)_+\). The term \(\varepsilon\nabla f\) on
\(\{\psi>\varepsilon\}\) is dominated by \(\psi|\nabla f|\). In the
quotient the extra weighted-gradient term is bounded by
\(\|f\|_\infty |\nabla\psi|(\varepsilon/\psi)\one_{\psi>\varepsilon}\);
both go to zero in \(L^2\). The trap and Coulomb terms follow by domination
by \(\|f\|_\infty^2(U+gV)\psi^2\).
Compact interior smoothing is valid since physical collisions are nodal
points. No boundary smoothness is used.

\paragraph{The three angular trials.}
With angle divided by \(\pi\), define \(F_1\) on the circle of period two:
zero up to \(1/4\), rising linearly to one at \(5/12\), equal to one
until \(11/12\), falling linearly to zero at \(13/12\), and zero
thereafter. Rotations by \(2\pi/3,4\pi/3\) give \(F_2,F_0\), respectively.
They sum to one and each equals \(\delta_{ij}\) on \(C_j\).
On a derivative sector \(\cos(3\arg z)\le-1/2\).
For \(r\le1\) inside \(D_g\) there, \eqref{eq:tails} gives
\[
 r^2\le Cg e^{3|w|^2/8},\qquad
 0<\chi_g\le Cg r e^{-9|w|^2/8}.
\]
Using \(|\nabla F_i|\le C/r\) and the radial Jacobian \(r\),
integration gives \(O(g^3)\). For \(r\ge1\) the free-state sign gives
\(e^{-S_0/8}\le Cg r^{-3}\).
Together with \eqref{eq:tails} this bounds
\(\chi_g^2\le Cg^4 r^{-6} e^{-S_0/2}\). These estimates prove
\(\E_g(F_i)\le C g^3\); they also show that the possible angular
singularity is admissible. A cutoff on \(\varepsilon<r<2\varepsilon\)
costs \(O_g(\varepsilon^2)\) in the form. Equivalently use the preceding
compact interior approximation, since the axis lies outside \(D_g\).

\paragraph{Why the fourth mode separates.}
Compactly supported smooth trials in a free positive wedge eventually lie
in \(D_g\), by \eqref{eq:tails}. Their energies converge to the free
ones. Conversely, unit low-energy Dirichlet eigenvectors extended by
zero are bounded in the oscillator form norm since \(V\ge0\).
Its embedding is compact in \(L^2\). A limit vanishes on each compact
free-negative region by uniform convergence of \(\chi_g\). To see that
the limit belongs to \(H_0^1(D_0)\), remove the common axis by logarithmic
cutoffs zero for \(r<\varepsilon^2\), one for \(r>\varepsilon\), of
longitudinal Dirichlet cost \(O(1/|\log\varepsilon|)\). First truncate
the function and localize; away from the axis use the zero trace on each
Lipschitz wedge. Form lower semicontinuity, preservation of
orthonormality and the min--max principle now give convergence of every
fixed Dirichlet eigenvalue. The wedge oscillator energies are
\(2n+3m+1+3(k+1)\) with \(n,k\ge0,m\ge1\). The direct sum starts at
\(7,7,7,9\), proving \(\lambda_3(A_g)\to2\).

The simultaneous three-cycle rotation of \(z,w\) commutes with \(A_g\).
The physical trials \(\psi(F_0+\omega F_1+\omega^2 F_2)\) and its
conjugate, \(\omega^3=1,\omega\ne1\), lie in opposite characters. Their
squared norms tend to \(1/2\); the upper energies are \(O(g^3)\). There
is one ground vector in the trivial character. The fourth gap, and real
conjugation on the two other characters, show that there are exactly
three low eigenvalues \(0,\gamma_g,\gamma_g\) with
\(0\le\gamma_g\le Cg^3\). The variational recovery below will also show
\(\gamma_g>0\), without using a separate topology theorem.

\paragraph{From trials to every low vector.}
Set \(v_i=\sqrt6\,(\psi_g)_+F_i\). The positive-part contraction and the
free plateau give \(\|v_i-e_i\|\le Cg\). High-space coercivity
\(\lambda_3\ge1\), applied in \(L^2(D_g)\), gives
\(\|(I-P_g)v_i\|^2\le a_g(v_i,v_i)\le Cg^3\), identifying supported
vectors with their zero extensions. Thus for \(d=\|(I-P_g)P\|\),
Cauchy--Schwarz on three coefficients gives \(d\le C(g+g^{3/2})\).
The two projections have the same rank. The restriction \(P_g|_S\) is
onto its image of dimension three and has inverse norm at most
\((1-d^2)^{-1/2}\). If \(v=P_gu\), \(u\in S\), then
\(\|(I-P)v\|\le\|P_gu-u\|\le d\|u\|\). It follows that
\(\|P-P_g\|\le d+d/\sqrt{1-d^2}\). For the ground vector
\(\|\phi_g-\phi_0\|\le\sqrt2\|\psi_g-\psi_0\|=O(g)\).
Here and until strict separation is shown, \(P_g^0=\phi_g\phi_g^*\)
means the indicated one-dimensional projection; once \(\gamma_g>0\)
it is the full ground projection. Subtraction gives \eqref{eq:proj}.

In particular, if \(u\) is any unit low vector,
\(Pu=\psi_0\sum c_i\one_{C_i}\), then
\(0\le1-\sum_i|c_i|^2/6\le Cg^2\).
For a soft vector \(|\sum_i c_i|\le\sqrt{18}\|\phi_g-\phi_0\|\).
Also \(\|\one_{D_0^c}u\|^2\le Cg^2\).
A mass bound for the original ground state alone would not suffice for
any of these assertions about arbitrary low vectors.
\section{The Coulomb coefficient and its variational error}\label{sec:coef}
This section identifies the scalar capacity without inferring a spectral
rate from the capacity. We give the somewhat different truncations for
the upper and lower bounds: the former controls a chosen function,
the latter all approximate minimizers.

\subsection{First response at the cubic neck}
Let \(b(w)=\pi^{-1}e^{-3|w|^2/2}\). Define the response
\(A(w)=-b(w)^{-1}\nabla_z\dot\chi_0(0,w)\); its two components will be
written \(A_u,A_v\). Set \(B=A_u-iA_v\), and put
\begin{equation}
 I=\int_{\R^2}e^{-3|w|^2}\big(|B(w)|^3+\re(B(w)^3)\big)\ds w .
 \label{eq:I}
\end{equation}
For an explicit evaluation without
an unknown eigenvector, let \(\ell_{12}=\sqrt2p\),
\(\ell_{13}=(p+\sqrt3q)/\sqrt2\),
\(\ell_{23}=(-p+\sqrt3q)/\sqrt2\). For \(t,k>0\) define
\[
 s=e^{-t},\quad a=1-s^2,\quad D_x=1+2ka,\quad
 D_y=1+\tfrac{2k}{3}(1-s^6),\quad Q=ks^6/D_y,\quad
 M=\frac{ka^2}{4s^2D_x^{5/2}D_y^{1/2}} .
\]
With \(T_{12}=(-12,0)\), \(T_{13}=(6,6\sqrt3)\),
\(T_{23}=(6,-6\sqrt3)\), the formula is
\begin{equation}
 A(w)=\int_0^\infty\!\int_0^\infty
   M\sum_{i<j}T_{ij}\big(e^{-Q\ell_{ij}^2}-1\big)
       \frac{\ds k}{\sqrt{\pi k}}\,\ds t .
 \label{eq:resp}
\end{equation}
For clarity, write \(V=\sum\int_0^\infty e^{-k|r_i-r_j|^2}\ds k/\sqrt{\pi k}\).
In the antisymmetric sector the first variation is
\(\dot\chi_0=-(H_0-E_0)^{-1}_{\perp}(V-\langle V\rangle_0)\psi_0\).
The inverse on this centered source is the time integral of the shifted
free heat semigroup. After factoring off the Gaussian ground envelope, the free
cubic polynomial evolves by the Ornstein--Uhlenbeck kernel. For one
longitudinal pair let \(e=b_i-b_j\), where the \(b_i\) are the standard
basis of \(\R^3\). Put \(D=e\cdot\nabla_x\),
\(L_e=I-ka\,ee^\top/D_x\) and let \(\Delta_3\) denote the longitudinal Vandermonde.
Completing the square gives the pair convolution
\[
 \frac{s^3 e^{-ks^2(x_i-x_j)^2/D_x}}{\sqrt{D_x}}
 \left[\Delta_3(L_ex)-\frac{ka^2}{4s^2 D_x}
                     (D^2\Delta_3)(L_ex)\right].
\]
The ordinary heat correction vanishes since the cubic is harmonic, and
the rank-one correction terminates at \(D^2\). The transverse factor is
\(D_y^{-1/2}e^{-Q\ell_{ij}^2}\). Differentiate at zero longitudinal
relative coordinate, divide out the free cubic normalization, and
multiply by the \(s^{-3}\) factor in the reduced inverse. For example
for pair 12 the direction is \(\sqrt2\partial_u\);
\(D^2\re\zeta^3=12u\), and the tilt at the argument gives \(u/D_x\).
The two rotated directions give the other displayed vectors.
The free-projection term has zero linear derivative.
Since the \(T_{ij}\) sum to zero, subtract one \emph{before} integrating.
Here is the justification for taking this derivative of a singular
source. First restrict \(k\) to a compact subinterval of \((0,\infty)\)
in the \emph{whole pair sum} and center it. The truncated source is
Schwartz. Its time integral can be differentiated on finite time
intervals; beyond time \(T>1\), one free heat step maps \(L^2\) to
local \(C^1\), while the remaining centered evolution decays
exponentially in \(T-1\) by the free antisymmetric gap. This estimate
applies to the sum, not to an individual pair. Removing the \(k\)
cutoffs gives source convergence in \(L^2\) by domination by
\(V|\psi_0|\in L^2\); the bounded reduced inverse gives \(L^2\)
convergence of the response. On collision-free compacts the sources
also converge smoothly, so interior elliptic estimates give local
\(C^1\) convergence of the response there. On the integral side
\(|1-e^{-Qd}|\le Qd\) and the following finite measure permit the
same limit. At transverse collisions the extension follows from the
gradient continuity proved below.

Indeed put \(x=s^2,\ y=2k(1-x)/(1+2k(1-x))\) and
\(h=1-y+y(1+x+x^2)/3\). Then \(Q=yx^3/[2(1-x)h]\) and the measure
\(MQ\,\ds t\ds k/\sqrt{\pi k}\) becomes
\[
 \ds\beta=\frac{x(1-x)^{-1/2}y^{3/2}(1-y)^{1/2}}
 {32\sqrt{2\pi}\,h^{3/2}}\,\ds x\ds y\quad(0<x,y<1).
\]
It is finite since \(h\ge1/3\). Let
\(F(d)=\int(1-e^{-Qd})\,\ds\beta/Q\). It is strictly increasing and
\(0<F'(d)\le\beta((0,1)^2)\). In particular
\(A=(6(X+Y),6\sqrt3(X-Y))\) where \(X=F(\ell_{12}^2)-F(\ell_{13}^2)\)
and \(Y=F(\ell_{12}^2)-F(\ell_{23}^2)\).
Consequently \(|B|\le C|w|^2\) and \(|\nabla B|\le C|w|\).
At \(q=0,p>0\), \(X=Y>0\); here \(B>0\).
By continuity the integrand is positive on an open set; its polynomial
bound with the Gaussian gives \(0<I<\infty\).

In microscopic coordinates \(\xi=z/\sqrt g\), write
\(p_B(\xi)=\re(\xi_{\mathbb C}^3-B\xi_{\mathbb C})\).
The physical profile \(\Phi_g=g^{-3/2}\psi_g(\sqrt g\,\xi,w)\)
is close to \(\Phi=bp_B\). We will need an additive estimate usable
on \emph{growing} cylinders \(|\xi|\le T,\ |w|\le S\). For \(S\ge1\),
\(T\ge1\), \(\sqrt g\,T\le1\), and small \(g\),
\begin{align}
 |\Phi_g-\Phi|&\le d|\xi|,\label{eq:d}\\[-2pt]
 d&\le C\left[gT^4+\sqrt g\,T (1+S)^4
      \left(1+\log\frac{2(1+S)}{\sqrt g\,T}\right)
      +g(1+S)^4+g^2(T^2+S^2)\right].\nonumber
\end{align}
Here and below \(C\) is independent of the cutting parameters. We detail
the regularity used to get this uniformity. On a fixed small complex
coupling circle, \(\chi\) is bounded by the weighted estimates above. On
\(B_{8L}\), \(L=1+S\), its Laplacian is bounded by \(C(L^2+V)\).
For each pair-plane projection \(P_j\), the singular term is a constant
times \(|P_jx|^{-1}\). In four dimensions, for \(b_1<2\),
\(b_1+a_1<4\), the convolution of \(|x-y|^{-a_1}\) on the radius
\(T_1\) ball with \(|P_j y|^{-b_1}\) is at most
\(4\pi^2T_1^{4-a_1-b_1}/[(2-b_1)(4-a_1-b_1)]\).
Indeed transverse disk convolution is maximized by coincident centers
(layer cake); the radial and angular integrals separate.
The Newtonian kernel is \(1/(4\pi^2|x|^2)\).
Taking half differences of this kernel (order \(a_1=5/2\)), and using
interior harmonic gradient bounds for the remainder, gives a
\(C^{0,1/2}\) seminorm \(O(L^{7/2})\) on \(B_{4L}\).
Antisymmetry now bounds each \(V_j\chi\) by
\(CL^{7/2}|P_jx|^{-1/2}\). Applying the same convolution bound to the
gradient kernel \(a_1=3\) and the harmonic remainder gives a continuous
gradient bounded by \(CL^4\) on \(B_{2L}\). Continuity here follows also
by excising a small kernel ball, with cost \(O(\delta^{1/2})\) uniformly.
Using the zero on each collision plane once more gives
\(\|\Delta\chi\|_{L^\infty(B_{2L})}\le CL^4\). Splitting the gradient
kernel at distance \(2h_1\), and using its derivative \(O(|x|^{-4})\)
on the complement, yields on \(B_L\) the modulus
\(CL^4h_1(1+\log(2L/h_1))\). Numerical constants may be enlarged by
using \(2L\) in place of \(L\).

Difference quotients and local averages give holomorphy of pointwise
gradients by uniform convergence. Cauchy's formula transfers the modulus
to \(\dot\chi_0\) and bounds the gradient of
\(\chi_g-\psi_0-g\dot\chi_0\) by \(Cg^2L^4\).
The first response agrees with \eqref{eq:resp} first off the transverse
collision lines and then everywhere by continuity. For the rescaled free term,
the gradient of \(b(e^{-g|\xi|^2/2}-1)\re\xi_{\mathbb C}^3\) is
\(O(gT^4)\) in absolute value. The rescaled linear term differs in
gradient from \(-b A\) by the modulus at \(\sqrt g T\), and the analytic
tail costs \(O(g L^4)\). Normalization adds \(O(g^2(T^2+S^2))\).
Integrate the resulting gradient comparison from the exact odd-axis zero
to obtain \eqref{eq:d}.

\subsection{Cell energies and the absolute capacity}
On each fiber, the weight is \(b^2(p_B)_+^2\); the free positive angular
ends carry constants \(c_i\). The critical values of
\(P_B(\xi)=\xi_{\mathbb C}^3-B\xi_{\mathbb C}\) are \(\pm s_*\) with
\(s_*^2=4B^3/27\). If \(x=\re s_*>0\), write \(y=\operatorname{Im}s_*\). The preimage
of the open right half-plane has a degree-one component and a degree-two
component: the monodromy of its single simple branch point is a
transposition. On the latter there is a half-plane coordinate \(q_*\)
in which \(P_B=(x/2)(q_*+q_*^{-1})+iy\). This follows by cutting from
the branch point to the boundary and gluing the same two sheets in
both covers. Put \(q_*=t e^{i\theta}\).
The full radial resistance is
\(\int_0^\infty(p_B^2 t)^{-1}\ds t=2/(x^2\cos^2\theta)\).
Thus radial Cauchy--Schwarz gives minimum energy
\(\pi x^2(c_i-c_j)^2/8\) before the \(b^2\) factor. Equality is attained
by \(f_*=(c_it^2+c_j)/(1+t^2)\). The remaining component is constant.
When \(x=0\) all three sheets are univalent over the open half-plane,
with zero minimum. Since \(x^2=2(|B|^3+\re(B^3))/27\), integration,
cyclic symmetry of the three edges and \eqref{eq:I} give the form
\begin{equation}
 \mathcal Q(c)=\frac{I}{324\pi}\sum_{i<j}(c_i-c_j)^2 .
 \label{eq:qc}
\end{equation}
The edge is unambiguous on each open transverse sector: for
\(p>0,\ |q|<p/\sqrt3\), both \(X,Y>0\), whence
\(|\arg B|<\pi/3\). Deform there to \(B>0\); the same two ends are
joined throughout. Opposite transverse sectors give the same edge,
and the cyclic permutations give the other two. This also gives a
measurable choice of \(f_*\), without using a transverse derivative
at degeneracy.

\begin{prop}\label{pr:cap}
For three fixed interior reservoirs, one per chamber, the energy infimum
at values \(c=(c_i)\) satisfies
\[
 \left|g^{-3}\E_g^{\rm res}(c)-\mathcal Q(c)\right|
     \le C_B\,\osc(c)^2\rho(g).
\]
For two fixed reservoirs in distinct chambers with values zero and one,
\(\capg/g^3=I/(216\pi)+O_B(\rho(g))\).
\end{prop}
\paragraph{Upper bound: constructing a trial.}
Normalize \(0\le c_i\le1\). The angular baseline
\(F_\angle=\sum c_i F_i\) is exact on the reservoir interiors. On
\(r\le1\) its derivative support and \eqref{eq:tails} confine positive
mass to \(r^2\le Cg e^{3|w|^2/8}\). After radial integration its energy
density in \(w\), divided by \(g^3\), is bounded by
\(Ce^{-15|w|^2/8}\). If \(r\ge R\sqrt g\), this additionally requires
\(Ce^{3|w|^2/8}\ge R^2\), giving \(O(R^{-10})\). On \(r\ge1\)
the earlier \(g^4r^{-6}e^{-S_0/2}\) bound applies. The angular energy
in either physical tail \(|w|\ge S\) or \(r\ge R\sqrt g\), divided by
\(g^3\), is thus bounded by \(C(e^{-15S^2/8}+R^{-10}+g)\).

Here is a recovery with uniform control even as the cell pinches.
Set \(s_0=S+2,\ R\ge C_0s_0,\ T=2R\), and \(0<\epsilon,\tau\le1\);
\(C_0\) is fixed large enough that \(|B|/R^2\le1/16\) on
\(|w|\le s_0\). Replace \(F_\angle\) inside \(|\xi|\le2\) by a bounded
Lipschitz baseline \(h_0\), constant on the unit disk, using linear
radial interpolation. Let \(\alpha_R\) go linearly from one to zero on
\([R,2R]\), and \(\beta_\epsilon(p)\) from zero to one on
\([\epsilon,2\epsilon]\). Set
\[
 f=h_0+\beta_\epsilon(p_B)\alpha_R(|\xi|)(f_*-h_0),
\]
extending by \(h_0\) on \(p_B\le0\). The unweighted fiber integral of
\(|\nabla f_*|^2\) is \(\pi(c_i-c_j)^2/3\) by the explicit radial
formula and conformal invariance. Moreover harmonicity gives
\[
 \int_{|\xi|<T,\ 0<p_B<2\epsilon}|\nabla p_B|^2
  =\int_{|\xi|=T}\min(2\epsilon,(p_B)_+)\partial_n p_B
  \le C T(3T^2+|B|)\epsilon.
\]
The four product-rule terms now give
\(\int_{|\xi|<T}|\nabla_\xi f|^2\le C(R^2+R^3/\epsilon)\).
On the positive collar \(p_B^2\le4\epsilon^2\), so its energy change
is at most \(C b^2(R^3\epsilon+R^2\epsilon^2)\). On either large end,
\(|P_B-iy|\ge|\xi|^3/2\) and the larger of \(|q_*|,|q_*^{-1}|\) is
at least \(|P_B-iy|/x\). The explicit solution and its derivative give
\(|f_*-c_i|\le C|B|^3|\xi|^{-6}\),
\(|\nabla f_*|\le C|B|^3|\xi|^{-7}\).
For \(p_B>0,\ |\xi|\ge R\), the endpoint is in the appropriate angular
plateau since \(\cos(3\arg\xi)>-|B|/R^2\).
Multiplying by \(b^2p_B^2\) and integrating the glued annulus therefore
costs \(CR^{-6}\int b^2|B|^6\ds w=O(R^{-6})\).

Convolve \(f\) in \(w\) at scale \(\tau\) with a nonnegative unit-mass
kernel on the unit disk with integrable derivative. Write \(G\) for
the convolution and \(H=\eta G+(1-\eta)F_\angle\), where \(\eta(w)\)
is one on \(|w|\le S\), zero on \(|w|\ge S+1\), and linear in \(|w|\)
between. For \(H(\xi,w)=h(\sqrt g\,\xi,w)\), the exact change of variables is
\[
 g^{-3}\E_g(h)=\tfrac12\int_{\R^4}(\Phi_g)_+^2
     (|\nabla_\xi H|^2+g|\nabla_w H|^2)\,d\xi\,dw
\]
for trials defined on both signs (for a general competitor integrate
only where \(\Phi_g>0\)). Our transverse derivative is \(O(1/\tau)\),
supported in \(|\xi|<T,\ |w|<S+1\). The limiting weight \(b^2(p_B)_+^2\) is
\(O(s_0R^6)\)-Lipschitz in \(w\) there; by \eqref{eq:d}, \(|(\Phi_g)_+^2-(bp_B)_+^2|=O(R^4d)\) there
when \(d\le1\), by the positive-part contraction. Thus there is no
uncontrolled term from points where the signs differ.
On the transition annulus, convexity gives
\[
 |\nabla_\xi H|^2\le\eta|\nabla_\xi G|^2+(1-\eta)|\nabla_\xi F_\angle|^2.
\]
Estimate the angular term with the \emph{physical} weight \((\Phi_g)_+^2\)
and the \(|w|\ge S\) tail above. Outside \(|\xi|<T\) the whole trial
is \(F_\angle\), covered by the physical radial tail. No unweighted
gradient bound is needed for \(F_\angle\) at the axis. Only for \(G\)
on \(|\xi|<T,\ |w|<S+1\) do we use the weight comparison, then Jensen's
inequality for the convolution and translation of the limiting weight.
The unweighted gradient bound for \(f\) on the enlarged disk
\(|w|<S+1+\tau\) controls both errors. Together these estimates give
\begin{align*}
 C\big[&R^{-6}+s_0^2(R^3\epsilon+R^2\epsilon^2)
 +s_0^2(R^3/\epsilon)(s_0 R^6\tau+R^4d)\\
 &+g\tau^{-2}s_0^2R^8+e^{-15S^2/8}+R^{-10}+g\big].
\end{align*}
The trial equals the baseline beyond \(2R\sqrt g\), hence respects the
actual fixed reservoirs when \(R\sqrt g\to0\).
\paragraph{Upper-bound cutoffs.}
With \(L=\log(1/g)\), choose
\[
 S=\sqrt L,\qquad R=g^{-1/64},\qquad
 \epsilon=g^{9/64},\qquad \tau=g^{3/8}.
\]
Then \(d=O(g^{31/64}L^3)\). The end, collar and smoothing terms are
\(O(g^{6/64}L^{3/2})\); the eigenstate-error term is
\(O(g^{15/64}L^4)\) and transverse energy \(O(g^{8/64}L)\).
The resulting excess is \(O(g^{3/32} L^{3/2})\).
This derivation uses no inverse power of a small critical value.
\paragraph{Lower bound: anchoring actual competitors.}
Take clipped approximate minimizers \(0\le h\le1,\ \E_g(h)\le B_0g^3\),
available by the upper estimate. Fix \(r_*<1\). In each occupied wedge
choose a fixed radial annulus containing the reservoir projection and
\([r_*/2,r_*]\), leaving an angular margin \(\delta/100\) from both
nodal rays. Cross this with the disk \(|w|\le S\). The Poincar\'e
constant for the annular sector is uniformly bounded, by a polar
rectangle comparison. Tensorizing with the disk gives \(C(1+S^2)\);
anchoring instead at the reservoir value \(c_i\) loses at most
\(2(1+\operatorname{vol}(\mathrm{region})/\operatorname{vol}(B_i))\).
On this region \(\psi_g\ge c\delta e^{-3S^2/2}\) provided
\(g\delta^{-1}e^{3S^2/8}\) is small, by \eqref{eq:tails}. Thus
\[
 \int_{\mathrm{region}} |h-c_i|^2
 \le C(1+S^4)\delta^{-2} e^{3S^2}\E_g(h).
\]
For two electrodes use the average of \(h\) on a fixed positive-volume
reference interior in the unused chamber as \(c_2(h)\): Cauchy--Schwarz
there supplies precisely the same anchoring inequality. This scalar need
not be a value of \(h\) on that set.

For free angles \(\varphi\) satisfying \(\cos(3\varphi)\ge\delta/4\),
\(|w|\le S,\ R\sqrt g/2\le r\le r_*\), the same sign comparison gives
\(\psi_g^2\ge c\delta^2 e^{-3S^2}r^6\) whenever
\(R^2\delta e^{-3S^2/8}\) is sufficiently large. Radial
Cauchy--Schwarz integrates \(1/(\psi_g^2 r)\). Averaging the far end over
\([r_*/2,r_*]\) gives, at any measurable graph
\(r_g(\varphi,w)\in[R\sqrt g/2,2R\sqrt g]\) in this tube,
the following estimate. Let \(A_i\) consist of pairs \((\varphi,w)\)
with \(|w|\le S\), \(\varphi\) in the angular sector of \(C_i\), and
\(\cos(3\varphi)\ge\delta/4\). Then
\begin{equation}
 \int_{A_i}|h(r_g,\varphi,w)-c_i|^2\ds\varphi\ds w
 \le CB_0\delta^{-2}e^{3S^2}[R^{-6}+g^3(1+S^4)].
 \label{eq:end}
\end{equation}
The radial energy in the containing tube is bounded by the total
energy. No derivative of the endpoint graph enters. We use this estimate on the smooth fiberwise endpoint
graphs described next.

Keep fibers \(|w|\le S,\ x=\re s_*\ge\eta\), and retain
\(|\theta|\le\pi/2-\delta\), \(L_w^{-1}\le |q_*|\le L_w\) with
\(L_w=2R^3/x\). If \(|B|/R^2\le c\delta\) with sufficiently small
absolute \(c\), then \(L_w\ge2\), \(|\xi|\le2R\) on the strip and
\(p_B\ge x\sin\delta\). At its outer and inner endpoints
\[
 P_B=R^3 e^{\pm i\theta}+iy+\frac{x^2}{4R^3}e^{\mp i\theta}.
\]
In particular \(R/2<|\xi_\pm|<2R\), since
\(|s_*|/R^3\le (|B|/R^2)^{3/2}\). Dividing
\(\xi_\pm^3=P_B+B\xi_\pm\) by \(R^3\) shows
\(\cos(3\arg\xi_\pm)\ge\delta/4\). The angular derivative is
\[
 \frac{\ds\arg\xi_\pm}{\ds\theta}
 =\pm\re\left(\frac{R^3 e^{\pm i\theta}-x^2 e^{\mp i\theta}/(4R^3)}
                        {3P_B+2B\xi_\pm}\right).
\]
After division by \(R^3e^{\pm i\theta}\), numerator and denominator
differ from 1 and 3 by \(O(|B|/R^2)\); its absolute value is between
\(1/6\) and \(1/2\). These endpoint graphs stay in their own end sectors;
the trace on each agrees with its radial representative by interior
\(H^1\) approximation. Thus \eqref{eq:end} controls their integrated
squared errors. This change of angle does not differentiate in \(w\).

By \eqref{eq:d}, \(\Phi_g\ge(1-\sigma)bp_B\) throughout the strip, where
\(\sigma=C R d e^{3S^2/2}/(\eta\delta)\) and \(d\) uses \(T=2R\).
Suppose \(\sigma\le1/2\). The entire truncated strip is then physically
positive. Drop transverse energy and apply radial resistance there:
the true scaled energy is at least the integral of
\[
 (1-\sigma)^2\, b^2x^2\cos^2\theta\, (h_+-h_-)^2/4
\]
over the retained fibers and angles. The finite radial resistance is at
most the full resistance used above. Replacing \(h_+-h_-\) by its target
difference costs at most a constant times the root mean squared endpoint
error: use \((a+e)^2\ge a^2-2|e|\) for \(|a|\le1\), Cauchy--Schwarz,
and boundedness and integrability of \(b^2x^2\).
The omitted region \(x<\eta\) costs \(O(\eta^2)\) since the cell energy
has factor \(x^2\). The omitted angle costs \(O(\delta^3)\) by integrating
\(\cos^2\theta\); the tail costs \(O((1+S^6)e^{-3S^2})\) as
\(x^2\le C|w|^6\). Uniformly over this entire minimizing class the deficit
from \(\mathcal Q(c)\) is thus at most
\[
 C\left[\eta^2+\delta^3+(1+S^6)e^{-3S^2}+\sigma+
 \delta^{-1} e^{3S^2/2}(R^{-3}+g^{3/2}(1+S^2))\right].
\]
\paragraph{Lower-bound cutoffs.}
Use
\[
 S=\sqrt{L/32},\qquad R=g^{-1/16},\qquad
 \delta=g^{1/32},\qquad \eta=g^{1/16}.
\]
The sign and geometric conditions hold because
\(g\delta^{-1}e^{3S^2/8}=g^{245/256}\),
\(R^2\delta e^{-3S^2/8}=g^{-21/256}\), and
\(S^2/(R^2\delta)=O(Lg^{3/32})\).
Here \(d=O(g^{3/4}+g^{7/16}L^3+gL^2)\) and
\(\sigma=O(g^{15/64}L^3)\).
The radial trace term is \(O(g^{7/64}+g^{91/64}(1+L))\);
the transverse tail is \(O(g^{3/32}(1+L^3))\).
This proves the lower estimate on taking the infimum.
For two reservoirs, minimize \(1+c_2^2+(1-c_2)^2\) over the unused
value; its minimum is \(3/2\). This gives the lower coefficient
\(I/(216\pi)\). The upper trial uses \(c_2=1/2\). An affine rescaling
restores \(\osc(c)^2\) for the three-electrode statement. This completes
the proof of Proposition~\ref{pr:cap}.

\section{Fixed-interior recovery calibrates the soft gap}\label{sec:rec}
There is a nontrivial distinction between prescribing a constant on
a fixed physical electrode and prescribing an abstract chamber amplitude.
The next argument controls both directions of this comparison.

Let \(B_-\subset C_0,B_+\subset C_1\) as above, with free masses
\(m_\pm=\int_{B_\pm}\psi_0^2>0\). For any clipped competitor from an
infimizing sequence with energy bounded by \(C_Bg^3\) set
\(u=J_g(\psi_g h)\). The high-space gap gives
\(\|u-P_gu\|\le C_B g^{3/2}\).
Since \(\|u\|\le1/\sqrt2\), \eqref{eq:proj} gives \(\|u-Pu\|\le C_Bg\).
Write \(Pu=\psi_0\sum c_i\one_{C_i}\). On the two reservoirs these norm
bounds and \(\|\psi_g-\psi_0\|=O(g)\) imply
\[
 |c_0|\sqrt{m_-}\le C_Bg,\qquad
 |c_1-1|\sqrt{m_+}\le C_Bg .
\]
Moreover \(\big|\|P_g^s u\|^2-\|P^s u\|^2\big|\le Cg\).
For real coefficients the free soft norm is
\[
 \|P^s u\|^2=\frac{1}{18}\sum_{i<j}(c_i-c_j)^2
   =\frac{(c_1-c_0)^2}{12}
       +\frac{(c_2-(c_0+c_1)/2)^2}{9}.
\]
No value was fixed for \(c_2\). The spectral theorem implies
\(\E_g(h)\ge\gamma_g\|P_g^s u\|^2\); this inequality does
not require strict positivity of \(\gamma_g\) yet. Taking the infimum gives
\(\capg\ge\gamma_g(1/12-C_Bg)\).

For the reverse inequality choose the exact free soft vector
\[
 w_0=\psi_0[-\tfrac12\one_{C_0}+\tfrac12\one_{C_1}],\qquad
 u_g=P_g^s w_0.
\]
Then \(\|w_0\|^2=1/12,\ \|u_g\|^2\le1/12\), and
\(\|u_g-w_0\|\le Cg\). On compact neighborhoods strictly inside each
free chamber, all longitudinal pair separations stay nonzero and
\(\psi_g>0\) eventually. The equation
\[
 (H_0-E_0)(u_g-w_0)=(E_g-E_0+\gamma_g-gV)u_g
\]
holds there. On nested larger neighborhoods, smooth bounded coefficients,
bounded eigenvalues and bounded \(L^2\) norm give uniform \(H^m\) norms
of \(u_g\) by iterated elliptic estimates. The displayed residual is
then \(O(g)\) in each fixed \(H^m\) on smaller neighborhoods. Interior
elliptic estimates applied to the difference, together with the
\(O(g)\) global \(L^2\) difference, give an \(O(g)\) sup bound by
Sobolev embedding. The same proof gives
\(\sup|\psi_g-\psi_0|\le C_Bg\) there. Since \(\psi_0\) is bounded
away from zero on the two reservoir closures,
\[
 f_g=\tfrac12+u_g/\psi_g
   =\begin{cases} O_B(g)&\text{on }B_-,\\ 1+O_B(g)&\text{on }B_+.\end{cases}
\]
This is only an interior statement. Clipping the \emph{capacity trial}
\(\clip((f_g-\epsilon)/(1-2\epsilon))\), with
\(\epsilon=C_Bg<1/4\), gives the exact required values.
The chain rule in the closed transform form gives
\[
 \capg\le(1-2\epsilon)^{-2}\gamma_g\|u_g\|^2
       \le\gamma_g(1/12+C_B'g).
\]
In particular the strictly positive asymptotic capacity in
Proposition~\ref{pr:cap} forces \(\gamma_g>0\); the single ground
eigenvalue also implies that \(D_g\) has one component, because the Dirichlet form is a direct sum over open components, and
the positive ground vector has a nonzero component in every summand. This
connectivity observation is not the source of the rate.

Dividing the two comparisons proves the first estimate in \eqref{eq:gap}.
For the second one use
\[
 \frac{\gamma_g}{g^3}=\frac{\capg/g^3}{\capg/\gamma_g}.
\]
The denominator is eventually at least \(1/24\). The numerator has
error \(O(\rho(g))\) about \(I/(216\pi)\), while the denominator has
error \(O(g)\) about \(1/12\). Thus the rate error about \(\kappa\) is
\(O(\rho(g))\). In particular \(\rho(g)=O(g^{1/12})\) since
\(3/32-1/12=1/96\) and \(L^3e^{-L/96}\) is bounded.

\paragraph{Why both estimates matter.}
For a three-vertex triangle with all edge energies held fixed, changing
vertex masses leaves the two-electrode capacity unchanged but can split
the soft eigenvalue and change the time scale. For example take edge
coefficient \(a=\kappa g^3/18\) and masses
\((1+\varepsilon,1+\varepsilon,1-2\varepsilon)/6\).
The generalized eigenvalues above zero are \(\kappa g^3/(1+\varepsilon)\)
and \(\kappa g^3/[(1+\varepsilon)(1-2\varepsilon)]\);
the capacity stays \(3a/2\). One could choose
\(\varepsilon=1/\log(1/g)\). This triangle is not the physical model:
the physical estimates on actual trial vectors and the cyclic symmetry
rule out precisely this loss of control.

\section{Uniform times, prepared inputs and observation words}
Let \(Q_g=M_{D_g}-P_g\), \(\kappa_g=\gamma_g/g^3\). Spectral calculus
on \(D_g\), then zero extension, gives for every \(t\ge0\)
\[
 T_g(t)=P_g^0+e^{-\kappa_g t}P_g^s+R_g(t),\qquad
 R_g(t)=R_g(t)Q_g,\qquad \|R_g(t)\|\le e^{-t/g^3}.
\]
Since \(\kappa_g\ge\kappa/2\), the uniform scalar exponential error
is at most \(2|\kappa_g-\kappa|/(e\kappa)\) by maximizing
\(t e^{-\kappa t/2}\). Together with \eqref{eq:proj} this proves
\eqref{eq:full}. At \(t=0\) the two operators are \(M_{D_g}\) and
\(P\); their norm difference is at least one (take a supported unit
vector perpendicular to \(S\)). But on \(S\) we have
\[
 \|R_g(t)P\|=\|R_g(t)Q_g(P-P_g)\|\le \|P-P_g\|,
\]
which proves \eqref{eq:preg}, including zero. On the intrinsic clock
the coefficient error vanishes, proving the remaining assertions of
Theorem~\ref{th:s}. Similarly, with the same zero-extension convention,
\[
 \|J_g(1+A_g/g^3)^{-1}J_g^*-P^0-(1+\kappa)^{-1}P^s\|
   \le C[g+\rho(g)] .
\]
The high term is at most \((1+g^{-3})^{-1}\); the limit is a finite-rank
generalized resolvent, not a resolvent on the full ambient space.

\paragraph{The actual laws.}
Multiplication \(U_g f=\phi_g f\) is unitary from
\(L^2(D_g,\nu_g)\) to \(L^2(D_g,\ds x)\). The semigroup
\(U_g^*e^{-s A_g}U_g\) is Markov, conservative and symmetric. Indeed
the transformed form is \(\frac12\int|\nabla f|^2\ds\nu_g\).
Smooth compactly supported functions form a core since locally
\(\phi_g\) is smooth and positive. This form is regular, strongly local,
satisfies the Markov contraction property, and contains the constant
one with zero energy. The regular-form correspondence \cite{fot} hence
gives a diffusion for quasi-every start. The initial laws here have
bounded density relative to \(\nu_g\) and do not charge exceptional sets.
Equivalently all finite observations below can be defined directly by
this semigroup. The change from \(\psi_g^2\) to \(2\psi_g^2\)
doubles the norm squared and form together; it does not double the clock.

Let \(M_i=\one_{G_i}\) act by multiplication. Then \(M_i e_j=\delta_{ij}e_j\),
and \(\nu_g(G_i)=1/3\) exactly by three-cycle symmetry and the
partition. Only preservation of \(S\) in \(L^2\) is needed; a sharp
cell indicator need not preserve the Dirichlet form domain.
The choice at \(z=0\) is null. The limiting matrix in the \(e_i\) basis is
\[
 p_{ij}(t)=\tfrac13+e^{-\kappa t}(\delta_{ij}-\tfrac13).
\]
For a word \(a=(i_0,\ldots,i_n)\) and \(h_j=t_j-t_{j-1}\) the actual
cylinder probability, after conjugation, is
\[
 3q_{i_0}\langle\phi_g,\,
 M_{i_0}T_g(h_1)M_{i_1}\cdots T_g(h_n)M_{i_n}\phi_g\rangle .
\]
If a gap is zero, \(T_g(0)\) is the identity on supported vectors, as
required. Replacing both endpoint vectors by \(\phi_0\) costs at most
\(2\|\phi_g-\phi_0\|\) inside the prefactor, since all intermediate
operators are contractions. Now replace propagators by \(K\) from
\emph{right to left}. Every comparison suffix takes \(\phi_0\) into \(S\)
with norm at most one because each \(M_i\) preserves \(S\). Thus each
replacement costs at most
\(\epsilon_g=\sup_{t\ge0}\|(T_g(t)-K(t))P\|\), even for zero or
\(g\)-dependent gaps. The resulting probability is
\(q_{i_0}\prod_{j=1}^n p_{i_{j-1},i_j}(h_j)\). Summing the word errors
and dividing by two gives the explicit safe bound
\[
 \TV\le\frac{3^{n+1}}2[2\|\phi_g-\phi_0\|+n\epsilon_g].
\]
For \(n=0\) the initial law in fact matches exactly.
This proves the finite-observation assertion on both clocks.

Finally \(\nu_g(D_g\setminus D_0)\le\|\phi_g-\phi_0\|^2=O(g^2)\).
The initial density is at most three, and reversibility and the Markov
contraction preserve that bound at every time. Integrating on \([0,T]\)
proves the occupation claim. Vanishing occupation does not bound the
number of rapid recrossings: this is neither a path tightness result nor a
first-exit or first-hitting law.

\paragraph{Center of mass and interpretation.}
Tensoring with the normalized center-of-mass ground vector embeds the
same low subspace into \(L^2(\R^6)\). The shifted center-of-mass first gap
is one, so the fourth full mode has gap one for all small \(g\). Its
coordinate does not affect any observed label. For full-dimensional
reservoirs with compact closure inside the corresponding free chambers
the upper trials are independent of that coordinate. In the lower trace
proof, take the product region with the entire center-of-mass plane and
its normalized Gaussian measure. Its Poincar\'e constant is finite;
tensorization and the positive joint mass of the fixed reservoir yield
the same anchoring bound. All radial and fiber estimates integrate
against this probability. The fixed-interior recovery uses Sobolev
differentiation order \(m>3\) in dimension six. No product shape for reservoirs
is required. None of these statements identifies a soft excitation in
the full antisymmetric Hilbert space or a jump rate for unitary
real-time Schr\"odinger evolution.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}
\bibitem{cep} D. M. Ceperley, \emph{Fermion nodes}, J. Stat. Phys. \textbf{63}
(1991), 1237--1267. \href{https://doi.org/10.1007/BF01030009}{doi:10.1007/BF01030009}.
\bibitem{mit} L. Mitas, \emph{Structure of fermion nodes and nodal cells},
Phys. Rev. Lett. \textbf{96} (2006), 240402.
\href{https://doi.org/10.1103/PhysRevLett.96.240402}{doi:10.1103/PhysRevLett.96.240402}.
\bibitem{gla} M. Gladden, \emph{Exact fermion nodal classification and
explicit weak-coupling intervals in a harmonic trap}, Hexagon Math
\href{https://hexagonmath.org/2612.03951v1}{2612.03951v1} (2026).
\bibitem{bgk} A. Bovier, V. Gayrard and M. Klein, \emph{Metastability in
reversible diffusion processes II: precise asymptotics for small
eigenvalues}, J. Eur. Math. Soc. \textbf{7} (2005), 69--99.
\bibitem{post} O. Post, \emph{Spectral convergence of non-compact
quasi-one-dimensional spaces}, Ann. Henri Poincar\'e \textbf{7}
(2006), 933--973. \href{https://arxiv.org/abs/math-ph/0512081}{arXiv:math-ph/0512081}.
\bibitem{car} R. Carmona, \emph{Processus de diffusion gouvern\'e par la
forme de Dirichlet de l'op\'erateur de Schr\"odinger}, S\'eminaire
de Probabilit\'es XIII (1979), 557--569.
\bibitem{fot} M. Fukushima, Y. Oshima and M. Takeda, \emph{Dirichlet
Forms and Symmetric Markov Processes}, 2nd rev. ed., de Gruyter (2011).
\bibitem{llm} C. Landim, M. Loulakis and M. Mourragui, \emph{Metastable
Markov chains: from the convergence of the trace to the convergence of
the finite-dimensional distributions}, Electron. J. Probab. \textbf{23}
(2018), paper 95. \href{https://arxiv.org/abs/1703.09481}{arXiv:1703.09481}.
\bibitem{sc} J. Shumway and D. M. Ceperley, \emph{Path integral Monte
Carlo simulations for fermion systems: pairing in the electron-hole plasma},
J. Phys. IV France \textbf{10} (2000), Pr5-3--Pr5-16.
\href{https://arxiv.org/abs/cond-mat/9909434}{arXiv:cond-mat/9909434}.
\bibitem{bgm} T. Beck, M. Gupta and J. Marzuola,
\emph{Nodal set openings on perturbed rectangular domains},
\href{https://arxiv.org/abs/2204.12009}{arXiv:2204.12009} (2022).
\bibitem{cddm} M. Costabel, M. Dalla Riva, M. Dauge and P. Musolino,
\emph{Dirichlet problem on perturbed conical domains via converging
generalized power series}, J. Differential Equations \textbf{439}
(2025), 113379. \href{https://arxiv.org/abs/2408.02387}{arXiv:2408.02387}.
\bibitem{alm} L. Abatangelo, C. L\'ena and P. Musolino,
\emph{Ramification of multiple eigenvalues for the Dirichlet-Laplacian in
perforated domains}, J. Funct. Anal. \textbf{283} (2022), 109718;
\href{https://arxiv.org/abs/2606.03996}{corrigendum, arXiv:2606.03996} (2026).
\bibitem{abm} M. Assal, J.-F. Bony and L. Michel,
\emph{Metastable diffusions with degenerate drifts},
Ann. Inst. Fourier \textbf{75} (2025), 1--33.
\href{https://arxiv.org/abs/2202.02208}{arXiv:2202.02208}.
\bibitem{bm} J.-F. Bony and L. Michel, \emph{Real diffusion with complex
spectral gap}, \href{https://doi.org/10.4171/JST/517}{doi:10.4171/JST/517}.
\bibitem{mz} L. Michel and M. Zworski, \emph{A semiclassical approach to
the Kramers--Smoluchowski equation},
\href{https://arxiv.org/abs/1703.07460}{arXiv:1703.07460}.
\bibitem{cp} Z.-Q. Chen and J. Peng, \emph{Markov processes with darning
and their approximations}, Stochastic Process. Appl. \textbf{128}
(2018), 3030--3053. \href{https://arxiv.org/abs/1702.01898}{arXiv:1702.01898}.
\end{thebibliography}
\end{document}